\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=24mm,top=23mm,bottom=23mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,hyperref}
\hypersetup{hidelinks,pdftitle={The 11-primary class groups of three degree-24 line fields},pdfauthor={Christine Hughes}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\OO}{\mathcal O}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\FF}{\mathbb F}
\newcommand{\pp}{\mathfrak p}
\newcommand{\N}{\mathrm N}
\newcommand{\lab}[1]{\textup{\texttt{#1}}}
\title{The \(11\)-primary class groups of three degree-\(24\) line fields\\[3pt]
\large An application to \(x^2+y^3=z^{23}\)}
\author{Christine Hughes\\\small Independent researcher, Queensland, Australia}
\date{12 December 2026\\Preprint \(\cdot\) Not externally peer reviewed}
\begin{document}
\maketitle
\begin{abstract}
For the elliptic curves with Cremona labels \(864\mathrm a1,864\mathrm b1,864\mathrm c1\), we prove that the ordinary class number of the field of definition of a cyclic subgroup of order \(23\) is prime to \(11\). A putative unramified cyclic extension of degree \(11\) would split an explicitly certified set of primes. Their contribution to the Dedekind zeta explicit formula exceeds its unconditional upper bound. For the third field, 225,933 certified prime ideals of norm at most 3,138,593 exceed a sharpened ceiling by more than \(0.00133855325227634576\). The original certificate also proves the exclusion using 226,073 ideals, including 140 above this cutoff, with a surplus exceeding \(0.00015441522131243352\) over its original ceiling. The witnesses, prime labels, integer norm checks and directed bounds are available for replay. The three results supply exactly the hypotheses of Jaswal's Theorem B(a). Its application leaves \((3,-2,1)\) and \((-3,-2,1)\) as the only primitive solutions with nonzero coordinates.
\end{abstract}

\section{Statements}
For \(E/\QQ\) and a line \(\ell\subset E[23](\overline{\QQ})\), put
\[
 K_E=\overline{\QQ}^{\,\{\sigma:\sigma\ell=\ell\}},\qquad
 h_E=\#\Cl(\OO_{K_E}).
\]
The stabilizer preserves the subgroup as a set. A generator of the subgroup can have a larger field of definition. For the curves below the lines form one orbit, so that the isomorphism class of \(K_E\) is independent of the choice of \(\ell\).
\begin{theorem}\label{thm:main}
For each \(E=\lab{864a1},\lab{864b1},\lab{864c1}\), the ordinary class group of \(K_E\) has trivial \(11\)-primary part.
\end{theorem}
\begin{corollary}[Application of Jaswal]\label{cor:ferm}
For \(x,y,z\in\ZZ\) with \(\gcd(x,y,z)=1\), the solutions of \(x^2+y^3=z^{23}\) are exactly
\[
(\pm1,-1,0),\quad(\pm1,0,1),\quad(0,1,1),\quad(0,-1,-1),\quad(\pm3,-2,1).
\]
\end{corollary}
Jaswal states this implication with the three ordinary class-number hypotheses and reports the stronger values \(h_E=2\) under GRH \cite[Thm.~B(a), Table~7]{Jaswal}. Theorem~\ref{thm:main} discharges the hypotheses unconditionally and leaves the full class numbers undetermined. The modular reduction originates in Freitas, Naskręcki and Stoll \cite{FNS}. Jaswal supplies the global descent, the local exclusions and the implication to signed solutions. For \(\lab{864c1}\) our primary proof uses only 225,933 marked ideals below or at the production endpoint. A second comparison retains the entire original certificate.

Miller \cite[\S\S4--5, Lemma~5.1]{Miller} used the unconditional explicit formula for a Hilbert class field and element norms certifying principal primes in a totally real base field. Their splitting gives positive contributions large enough to constrain the class number. We apply this strategy to an order-11 quotient for mixed-signature fields. We use the general-signature explicit formula of Belabas, Diaz y Diaz and Friedman \cite[\S5]{BDDF}. Jaswal discusses class-group generation via the explicit formula in \S18.3 and uses optimized autocorrelation test functions in Appendix~A.1 \cite{Jaswal}. Our contribution is the specific marked relations, test coefficients and certified inequalities that exclude the quotient in these three fields. We use ordinary class field theory \cite{Neukirch} and exact ideal arithmetic \cite{Cohen}.

\paragraph{Overlap with recent public work.}
The public PARI/GP certificate of Magicalliuning \cite{Magicalliuning} addresses the same \(864\mathrm a1\) class-number input, using a different test function and PARI factor-base certification to establish the required splitting. We include our \(864\mathrm a1\) computation as a separate reproducibility route, without a priority claim. The \(864\mathrm b1\) and \(864\mathrm c1\) certificates are not supplied by that public code. The same public note contains a conditional square--cube transfer and a separate restricted \((3,4,23)\) sieve. The corollary below uses the full signed classification instead of bounding the \(23\)rd-power base, and includes the corresponding family of multiples.

\section{Identifying the three fields}\label{sec:fields}
In the short model \(Y^2=X^3+AX+B\), the fields and their invariants are as follows. All have degree 24 and signature \((2,11)\). The last column lists residue degrees in the maximal order. Write \(d=2^{36}3^{28}\).
\begin{center}
\begin{tabular}{lrrrrl}\toprule
Curve & \(A\)&\(B\)&\(j\)&\(\mathrm{disc}(K_E)\)& degrees at \(11\)\\\midrule
\lab{864a1}&\(-3\)&6&\(-216\)&\(-d\,23^{21}\)&24\\
\lab{864b1}&\(-24\)&48&\(-13824\)&\(-d\,23^{23}\)&8,8,8\\
\lab{864c1}&24&\(-16\)&1536&\(-d\,23^{21}\)&1,1,22\\\bottomrule
\end{tabular}
\end{center}
\paragraph{The marked generator.}
Put \(q=e^{2\pi i\tau}\) and
\[
u(\tau)=\frac{\sum_{a,b\in\ZZ}q^{a^2+ab+6b^2}}{\eta(\tau)\eta(23\tau)}.
\]
The theta series and eta product have weight one and the same quadratic character of discriminant \(-23\). The adjugate of the binary Gram matrix is equivalent to the original matrix by interchanging variables and negating one. The theta and eta transformation laws then give the same Fricke factor. Thus \(u\) is a rational modular function on \(X_0(23)\), invariant under Fricke. Its denominator has no interior zero. Its leading term \(q^{-1}\) and Fricke invariance give a simple pole at each of the two cusps.

For \(1\le k\le24\), let \(b_t=[q^t]u^k\). The 24 values in the orbit are obtained at \(\tau\) and \((\tau+j)/23\), \(0\le j<23\). Summing over the latter roots of unity gives the trace coefficient \(b_t+23b_{23t}\). The trace is a level-one modular function without finite poles, hence a polynomial in \(j(\tau)\). Its polar and constant terms determine it by successive subtraction of powers of \(j\). Evaluating at the three rational \(j\)-values and applying Newton's identities gives the monic polynomials \(P_E(U)\) of Appendix~\ref{app:poly}. The polynomials in Jaswal's data \cite{Data} satisfy \(G_E(X)=P_E(X+1)\) coefficientwise.

Reduction modulo 11, 5 and 5, respectively, is irreducible. Thus the 24 values in each fibre are distinct and form one Galois orbit. Since \(j\ne0,1728\), the automorphisms \(\{\pm1\}\) fix each line. Equivariance and distinctness identify the two stabilizers, so \(\QQ[U]/(P_E)\simeq K_E\). Quadratic twisting also acts by scalars on the lines. Exact real-root counts give the signature. In particular the first and third fields, which have equal discriminants, are distinguished by 11.

\paragraph{Maximal orders.}
The certificates give integral basis candidates as rational polynomials in \(U\). Reduction modulo \(P_E\) verifies all products in these bases and their trace discriminants. The computed discriminant of the candidate order \(O\) has only the prime factors \(2,3,23\). Thus only these primes can divide \([\OO_K:O]\). For each \(p\), form \(J=\sqrt{pO}\) in the candidate order \(O\) by lifting the kernel of the Frobenius power map on \(O/pO\) with \(p^s\ge24\). The three kernel dimensions in this prime order are \((18,20,21),(18,20,22),(18,20,21)\) for the three fields. Each multiplier of \(J\) is \(t/p\) with \(t\in O\), since \(p\in J\). Writing multiplication in an integral basis of \(J\), solve \(tJ\subseteq pJ\) over \(\FF_p\). In each of the nine tests the kernel in \(O/pO\) is zero. Thus \((J:J)=O\); the radical-idealizer criterion gives \(p\)-maximality. These checks identify the rings in which all norm and ideal statements below are made. The power-basis index is a separate integer, given by
\[
 \operatorname{disc}(P_E)=[\OO_K:\ZZ[U]]^2\operatorname{disc}(K).
\]
For \(\lab{864c1}\) its prime divisors include 47 and 101 as well as 2, 3 and 23. The census handles every index or ramification prime it encounters by decomposition in \(\OO_K\).

\section{An unconditional upper bound for forced splitting}\label{sec:bound}
Assume \(11\mid h_E\). A quotient of \(\Cl(\OO_K)\) of order 11 gives an ordinary unramified cyclic extension \(L/K\) of degree 11. The real places split completely. Hence \(n_L=264,\ r_1(L)=22,\ |D_L|=|D_K|^{11}\). Write the corresponding additive character as \(\chi:\Cl(\OO_K)\to\FF_{11}\). If \(\chi([\pp])=0\), then \(\pp\) splits into eleven primes of absolute norm \(Q=\N\pp\). We need prove this only for the distinct primes receiving weight.

Take the 150 nonnegative integers \(g_i\) specified in Appendix~\ref{app:weights}, extended by zero. Put \(G(x)=g_i\) on \([i/2,(i+1)/2)\), and
\[
 R_j=\sum_i g_i g_{i+j},\qquad f(x)=\frac{\int_{\mathbb R}G(t)G(t+x)\,dt}{R_0/2}.
\]
Thus \(f(0)=1\), \(f\) is even and nonnegative, and its support is \([-75,75]\). Its ordinates at \(j/2\) are \(R_j/R_0\) with linear interpolation. For any chosen subset of split primes and any finite sets of positive exponents, define
\begin{equation}\label{eq:W}
W=\sum_{\pp}\ \sum_{m}\frac{4\log Q}{Q^m+1}\,f(m\log Q).
\end{equation}
\begin{lemma}\label{lem:ef}
Under the assumed quotient, every such \(W\) satisfies
\begin{align}
 W &\le D_0+\int_0^\infty(1-f(x))H(x)\,dx+
                 \frac{(\sum_i g_i)^2}{11R_0},\label{eq:ceiling}\\
 D_0&=\log|D_K|-24(\gamma+\log(4\pi))-2,\qquad
 H(x)=\frac{24}{\sinh x}+\frac{2}{1+\cosh x}.\nonumber
\end{align}
\end{lemma}
\begin{proof}
Use the explicit formula for \(\zeta_L\) with \(F(x)=f(x)/\cosh(x/2)\) as in \cite[\S5, (18), (20), (21)]{BDDF}. On the two boundary lines \(\Re s=0,1\) the real part of its zero transform
\[
 2\int_0^\infty F(x)\cosh((s-\tfrac12)x)\,dx
\]
is the Fourier transform of \(f\), a nonnegative multiple of \(|\widehat G|^2\). The real part is harmonic. The horizontal-end contributions tend uniformly to zero as \(|\Im s|\to\infty\) by piecewise integration by parts on the compact support. The minimum principle gives nonnegativity throughout the strip, including at all nontrivial zeros. We may discard their contribution to obtain an upper bound on the prime sum. The prime factor is \(4\log Q/(Q^m+1)\) after the hyperbolic-cosine substitution. All omitted prime terms are nonnegative. The pole contributes \(4\int_0^\infty f(x)\,dx=(\sum g_i)^2/R_0\); this follows by integrating the autocorrelation on the full line and using evenness. Dividing the formula by eleven cancels the eleven copies of every selected prime and yields \eqref{eq:ceiling}.
\end{proof}

\paragraph{An exact numerical ceiling.}
Set \(\varepsilon=1-R_1/R_0\). From the squared \(L^2\)-distance of translates of \(G\) and the triangle inequality, \(1-f(k/2)\le k^2\varepsilon\) for \(k\ge0\). At \(2x=k+t,\ 0\le t\le1\), interpolation gives
\((1-t)k^2+t(k+1)^2=4x^2+t(1-t)\le4x^2+2x\). Integrating the geometric series for the two terms of \(H\) gives
\[
\int_0^\infty xH(x)\,dx=6\pi^2+4\log2<63,\quad
\int_0^\infty x^2H(x)\,dx=84\zeta(3)+2\pi^2/3<108.
\]
Thus the integral in \eqref{eq:ceiling} is at most \(558\varepsilon\).
The harmonic-number lower bound \(\gamma>H_{4096}-\log(4096)-1/(2\cdot4096)\) and \(\pi>3.1415926\) give \(D_0<44.963\) for \(a,c\) and \(D_0<51.234\) for \(b\). Here \(H_{4096}\) denotes the harmonic number. Substitution of the exact integer lags gives the two ceilings
\begin{equation}\label{eq:C}
 C_{a,c}=\frac{2024324050257183}{36398313941000},\qquad
 C_b=\frac{1126288938490597}{18199156970500}.
\end{equation}
In particular \(C_{a,c}=55.61587422808978403387\ldots\).

\paragraph{A sharper bound for the cutoff proof.}
On \(1\le x\le2\), \(t(1-t)\le1/4\). Thus the difference between the majorant \((4x^2+2x)\varepsilon\) and the interpolation majorant is at least \((2x-1/4)\varepsilon\ge7\varepsilon/4\). On the same interval \(H(x)\ge24/\sinh 2>6\), since \(e^2<8\). Integrating this saving over the unit interval and using the original majorant elsewhere bounds the integral in \eqref{eq:ceiling} by \((558-21/2)\varepsilon\). Here \(\varepsilon=773931/3308937631\). For \(\lab{864c1}\) the resulting upper bound is
\begin{equation}\label{eq:ctight}
 C'_c=C_{a,c}-\frac{21}{2}\varepsilon
     =\frac{2024234661226683}{36398313941000}.
\end{equation}
The two ceilings bound the same expression for any chosen set of split primes. Their exact difference is \(16252551/6617875262\).

\section{Three finite splitting certificates}\label{sec:arithmetic}
Write \((\alpha)\) for the integral principal ideal generated by a nonzero algebraic integer. We use the following elementary criterion to interpret a machine witness. For distinct marked prime ideals \(P_i\), verifying \(\alpha\in P_i^{e_i}\) for every \(i\) gives
\((\alpha)\subseteq\bigcap_i P_i^{e_i}=\prod_i P_i^{e_i}\).
If additionally \(|\N_{K/\QQ}\alpha|=\prod_i(\N P_i)^{e_i}\), the indices in \(\OO_K\) are equal, so the two ideals coincide. The criterion requires actual marked memberships even when distinct primes have the same norm.

\subsection{864a1: independent relations followed by transfers}
The first 215 primes are given by lattice or residue-field labels. For an ordinary label \((p,i,g)\) one constructs \((p,g(b_i))\) on the integral basis \(b_i\). Irreducibility of \(g\) and the index \(p^{\deg g}\) certify the residue field. At 2 and 3 the labelled Frobenius kernels and orthogonal component idempotents give the degree-two residue fields. The Hermite normal forms (HNFs) distinguish the primes even above the same rational prime.

The 215 principal factorizations give the exponent matrix \(M\), with rows indexed by relations. The vector \(v\) of character values on the primes satisfies \(Mv=0\) and \(\det M=3\bmod11\). Thus \(v=0\). Each of the next 56,547 factorizations has a new target with exponent one and cofactors from the seed set. Applying the character proves it vanishes on that target. All 56,762 credited ideals therefore split in \(L/K\).

For each factorization the independent checker formed the integer matrix of multiplication by \(\alpha\) and took its signed determinant. Membership in each required seed power was checked in the integral lattice, with powers compared against recursive ideal multiplication. This matters already over 5: reducing a matrix entrywise modulo \(p\) before squaring can give the wrong lattice modulo \(p^2\) even with the right index. An all-products HNF at this prime resolved a failed verifier pilot. Later degree-one marks were checked by evaluating at the stated root or by an explicit index-\(p\) HNF at exceptional marks, including ten transfers using another basis element. Each rational prime has a consistent marking; the check rejects duplicate targets. The full comparison also reconciled 29,620 historical witnesses to the canonical rows without crediting cumulative copies twice.

\subsection{864b1: a small subgroup and large degree-one primes}
Here 723 verified principal relations on 634 marked prime ideals generate an exponent lattice of index two in \(\ZZ^{634}\). Its presentation surjects onto the generated ideal-class subgroup. In particular every order-11 character vanishes on those 634 classes. Exactly 544 of the 1,224 prime ideals of norm at most 10,000 occur among these generators. For each of the other 680, an exponent-one relation with cofactors in the bank proves the same vanishing. Exhaustiveness was checked by decomposing rational primes up to 10,000, including the ramified places. In total, 10,189 marked prime-power memberships and the relevant signed determinants establish the 1,403 small factorizations.

Each large record specifies a rational prime \(q>10,000\), a root \(r\), the 24 coordinates of \(\alpha\), and \(h>0\). Reduction of the actual primitive generator \(b_1\) at \(r\) gives a degree-one prime \(P\), since the power-basis denominator here is a unit modulo \(q\). The evaluation of \(\alpha\) vanishes there. The integer norm satisfies \(|\N\alpha|=qh\) with \(q\nmid h\); hence \(P\) occurs exactly once and no other prime above \(q\) occurs. For \(t^v\Vert h\), the check proves \(t^v\le10,000\) or \(t\in\{2,3,23\}\). In the first case a factor above \(t\) has residue degree at most \(v\); in the second all primes above \(t\) are in the small census. Thus every cofactor dies under the character, and so does \(P\).

The fresh large-record norm proof reconstructed the generator and basis change. At each auxiliary completely split prime it checked the 24 distinct roots and residue homomorphisms. Their product gives the multiplication determinant modulo that prime. For coordinate vector \(a\), Hadamard gives \(B=(130\sum|a_i|)^{24}\), since the largest absolute structure constant is 26 and \(\sqrt{24}<5\). A common candidate sign of \(qh\) across coprime moduli of product exceeding \(B+qh\) proves the signed integer equality. Exact sieving and disjoint root labels give 2,344,382 distinct large targets in 154 shards. Of their norms 1,177,462 were positive and 1,166,920 negative. The scoring set is these targets together with the 1,224 small ideals.

\subsection{864c1: principal squares in the maximal order}
Put \(B=3{,}138{,}593\), the last rational prime of the production search. The primary proof uses 225,933 certified ideals of absolute norm at most \(B\), each with principal square. To locate this set independently, enumerate the primes of \(\OO_K\) by norm \(p^f\), including the endpoint. At primes outside the polynomial index and field discriminant, the irreducible factors of \(P_E\bmod p\) of degree \(f\) label the primes over \(p\). For \(p^2>B\) only linear factors can enter. At exceptional primes use full maximal-order ideal HNFs. Matching the two-generator marks to the census gives the following counts.
\begin{center}\small
\begin{tabular}{lrrrr}\toprule
Set & \(f=1\) & \(f=2\) & \(f=3\) & Total\\\midrule
All prime ideals of norm \(\le B\) & 225,928 & 108 & 8 & 226,044\\
Certified prime ideals of norm \(\le B\) & 225,928 & 5 & 0 & 225,933\\
Certified prime ideals of norm \(>B\) & 140 & 0 & 0 & 140\\\bottomrule
\end{tabular}
\end{center}
The 103 remaining quadratic and eight cubic primes receive zero weight. The 140 exterior ideals come from two earlier pilot intervals with 68 and 72 marks, respectively. The full certificate contains 226,073 distinct ideals. The production endpoint sets no upper norm limit on that certificate. Exactly two primes have norm \(B\), so the strict census has 226,042 ideals. Distinct residue roots or distinct maximal-order HNFs distinguish ideals sharing a norm. For example, the three primes over 23 have the same scalar residue of \(U\) and three different HNFs.

Each record specifies \(p\), a prime in the maximal-order decomposition of \(p\), a two-generator label \((p,z)\), and an integral element \(\alpha\). The archived full arithmetic verifier checks the residue degree \(f_P\), the signed norm and \(|\N\alpha|=p^{2f_P}\). It verifies \(z\in P\). The following two cases prove the marked equality \((\alpha)=P^2\).
\begin{itemize}
\item In 226,049 rows, the basis denominator is a unit at \(p\), \(z\equiv U-r\bmod p\), and \(r\) is a simple root of \(P_E\). The residue map identifies \((p,z)=P\). Lift \(r\) to a root modulo \(p^2\). Evaluation there maps the order onto \(\ZZ/p^2\ZZ\). Its kernel contains \(P^2\) and has the same index \(p^2\); vanishing of the evaluated numerator of \(\alpha\) proves membership in \(P^2\).
\item In the other 24 rows, an exact HNF computation gives \([\OO_K:(p,z)]=p^{f_P}=\N P\). Together with containment this proves \((p,z)=P\). Direct valuation gives \(v_P(\alpha)\ge2\). This includes records having no scalar-root annotation.
\end{itemize}
In both cases equality follows by the norm criterion. Thus \(2\chi([P])=0\), which gives \(\chi([P])=0\). As a check on ramification and degree conventions, the three seed ideals over 2 and the two over 3 have residue degree two and signed witness norms \(+16\) and \(+81\), respectively. The three seed ideals over 23 have signed norms \(+529\).
The four disjoint populations contain 1,147 seed, 201 high-pilot, 4,874 validation and 219,851 production ideals. The independent seal reconstructed every normalized input from the final archive and matched the 388 blocks to 97 completed process transcripts. The source ZIP was sealed on 3 December 2026. The subsequent audit matched signed norms and full square-ideal HNFs afresh for 227 rows, covering all 201 high-pilot marks, the 24 exceptional marks and both terminal ideals. The 111 omitted ideals were separately matched by full HNF, residue degree and norm above their ten rational primes.

\section{The strict comparisons}\label{sec:strict}
For \(a,c\) retain \(1\le m\le16\) in \eqref{eq:W}. A sufficient independent sum for \(b\) retains those powers for small ideals and \(m=1\) for large ones. For \(k\le 2x<k+1\), evaluate \(f(x)\) by linear interpolation of \(R_k,R_{k+1}\) divided by \(R_0\), or zero beyond support. The lag sequence is decreasing. To bound the weight below, enclose \(\log Q\) between outward-rounded integer endpoints, use the lower endpoint in the numerator and the upper in the interpolant, and round each division down. Disjoint bins for large \(q\) in \(b\) use the smallest log numerator and largest denominator and log argument in each bin. The independent \(a,b\) implementation uses a \(10^{32}\) scale with correctly rounded 52-digit logarithms. The earlier \(c\) implementation used \(10^{39}\) and 45-digit logarithms. For the cutoff comparison, the audit encloses logarithms on a \(2^{-176}\) grid by range reduction and 64 positive terms of the atanh series with a geometric tail bound. It encloses each retained term and sums with the multiplicity of distinct ideals of its norm.

\paragraph{The primary comparison for \(\lab{864c1}\).}
For its 225,933 in-cutoff witnesses the score \(W_{\le B}\) satisfies the rigorous bounds
\[
 55.61475692498989814693 < W_{\le B} < 55.61475692498989814694 .
\]
The exact interval arithmetic gives
\[
 0.0013385532522763457610234256114385801598
 \le W_{\le B}-C'_c < 0.001338553252276346 .
\]
Against the original ceiling, this subset gives a deficit
\[
 0.00111730309988588693 < C_{a,c}-W_{\le B} < 0.00111730309988588695 .
\]

\paragraph{The original full certificate and the other two fields.}
Adding the 140 exterior witnesses adds \(0.00127171832119832046\ldots\) to the score. The upper bound \(C_{a,c}\) in \eqref{eq:C} already suffices for the resulting 226,073 ideals. For comparison the sealed endpoints and the earlier independent lower bounds are
\begin{center}\small
\begin{tabular}{lll}\toprule
Field & Lower endpoint in sealed proof & Independent lower bound, shortened down\\\midrule
\lab{864a1} & 55.616016477406405520056864599 & 55.61601647740640552005\\
\lab{864b1} & 61.977347072682838146 & 61.97220490811734548501\\
\lab{864c1}, full & 55.616028643311096467399489969 & 55.61602864331109646739\\\bottomrule
\end{tabular}
\end{center}
For \(c\), subtracting the original ceiling from the original sealed lower endpoint gives exactly
\[
 \frac{5620453702598949342707754942357829}
 {36398313941000000000000000000000000000}
 =0.000154415221312433520963\ldots .
\]
Repricing the \emph{same} full sum with the audit intervals gives
\[
 0.0001544152213124335214329280688502507118
 \le W_{\rm full}-C_{a,c} < 0.000154415221312434 .
\]
The change in the certified lower endpoint comes from outward rounding. The engineering stopping target was \(55.616\).

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Under an order-11 quotient the certified ideals of \S\ref{sec:arithmetic} split completely. For \(c\), Lemma~\ref{lem:ef} and \eqref{eq:ctight} give \(W_{\le B}\le C'_c\), in contradiction with the positive cutoff margin above. The full-set inequality independently contradicts \(W_{\rm full}\le C_{a,c}\) using the same archived square witnesses and the original ceiling. For \(a,b\) the respective lower bounds in the table exceed the ceilings in \eqref{eq:C}, again contradicting the quotient.
\end{proof}

\section{Application of the class-number theorem}\label{sec:descent}
\begin{proof}[Proof of Corollary~\ref{cor:ferm}]
The fields in \cite[Def.~2.7, Thm.~B(a)]{Jaswal} are precisely the three fields identified in \S\ref{sec:fields}. Theorem~\ref{thm:main} supplies all three hypotheses. The cited implication gives the full list. For a check on signs, in the three non-CM cases the ratios \(j/1728=y^3/z^{23}\) surviving the local analysis are \(-1/8,-8,8/9\). In a nonzero primitive triple one has \(\gcd(y,z)=1\), as a common prime would divide \(x\). Thus the reduced denominator must be \(|z|^{23}\). Only \(-8\) qualifies. With \(z=1\) one gets \(y=-2\), \(x^2=9\); with \(z=-1\) one would get \(x^2=-9\). Substitution and primitivity give the displayed zero-coordinate cases.
\end{proof}
For every positive \(m\), applying the corollary to \((x,y,z^m)\) preserves primitivity. At exponent \(23m\) the same eight triples occur for odd \(m\). For even \(m\) the twelve are
\[
(\pm1,-1,0),\quad(\pm1,0,\pm1),\quad(0,1,\pm1),\quad(\pm3,-2,\pm1)
\]
with independent signs. This settles the \(k=23\) part of Corollary E and the \(n=23\) entry of Corollary F of \cite{Jaswal}. In particular no strictly positive primitive triple occurs.

\begin{corollary}[Even multiples of the square exponent]\label{cor:3423}
Let \(k,\ell,m\) be integers with \(k\ge2\), \(\ell\ge1\) and \(m\ge1\).
There is no primitive signed integer triple \((a,b,c)\) with \(abc\ne0\) satisfying
\[
 a^{2k}+b^{3\ell}=c^{23m}.
\]
The same holds for any placement of the three powers in an equality of the form \(A+B=C\).
In particular this excludes the signature \((3,4,23)\), without a bound on the bases.
\end{corollary}
\begin{proof}
In the displayed orientation set \((x,y,z)=(a^k,b^\ell,c^m)\).
A prime divides a positive power of a nonzero integer exactly when it divides the integer, so primitivity is preserved. The triple is nonzero and satisfies \(x^2+y^3=z^{23}\). By Corollary~\ref{cor:ferm}, \(x=\pm3\). But a nonunit integral \(k\)th power cannot have absolute value \(3\) when \(k\ge2\), and a unit has absolute value \(1\).

For another placement, move all terms to one side and multiply by \(-1\) if necessary so that \(a^{2k}\) has coefficient \(+1\). Write the result as \(a^{2k}+\epsilon b^{3\ell}=\eta c^{23m}\), with \(\epsilon,\eta\in\{1,-1\}\).
Take \(x=a^k,\ y=\epsilon b^\ell,\ z=\eta c^m\) and apply the same argument, since \(3\) and \(23\) are odd. The signs are absorbed into \(y,z\), not into the original bases; thus this does not require \(\ell\) or \(m\) to be odd.
\end{proof}
The square--cube substitution and the conditional power-transfer idea occur in \cite{Magicalliuning,Jarosz}. For \((3,4,23)\), \cite[Corollary~8]{Jarosz} gives an all-base exclusion under Baker's explicit \(abc\) inequality, following an unconditional bounded-base verification. The present consequences use Corollary~\ref{cor:ferm} instead, with its class-number hypotheses already discharged. No priority is claimed for the transfer itself.

\paragraph{What the invocation of Theorem B(a) entails.}
The following is a dependency trace of that theorem. Result numbers in this paragraph and the next two refer to \cite{Jaswal}.
\begin{enumerate}
\item The modular reduction of \cite{FNS}, as used in Theorem 2.1 and Table 4, attaches the nonzero primitive solution to one of five residual representations up to the specified twists. Propositions 2.8--2.12 identify the full \(23\)-line fibre over the Frey \(j\); Lemma 2.15 excludes CM for the Frey curve itself. The CM reference representations \lab{27a1}, \lab{288a1} still require elimination.
\item On \(J_0(23)\) factor \(\lambda=T_2-3\) through the rational cusp subgroup. The constant and multiplicative kernels have order 11. Mazur's Eisenstein theory \cite{Mazur}, Raynaud's finite-flat results and the split toric description at 23 control the local images. Unramified characters are killed by ordinary class field theory. Propositions 3.13--3.14 then embed \(J(K)/\lambda J(K)\) in the \(S\)-units modulo eleventh powers, for \(S\) the primes over 23. Under \(11\nmid h(K)\) the \(S\)-unit dimension is \(12+\#S\) here. Independently verified support and localization ranks \(15,14,15\) on both non-CM exports establish the requisite bases.
\item Lemma 9.1 and Proposition 4.9 restrict the \(11\)-adic discs. For Proposition 9.2 the finite replays examined 528, 33,792 and 968 configurations. Each yielded one disc, respectively at \(j\equiv26,91,84\bmod121\). The tangent and torsion-direction tests and Lemma 5.9(i) turn these disc tests into uniqueness. The independent comparison with the cyclic shifts in Table S11 is one check on the marking. Theorem 9.3 handles the non-CM branches.
\item On the CM branches the corresponding intersections with the local cusp space have dimensions four and two. Sections 3.6--3.7 use division modulo the cusp class and the ray-class \(11\)-rank bound at the unique place over 23. The ordinary class-number input and cyclic residue units give rank at most one there. Lemmas 4.5 and 9.5 control the reduction to depth representatives and the fixed logarithm terms. The sieves at 89 and 43 and the weighted-logarithm exclusions lead to Propositions 9.9 and 9.13. Section 9.8 combines these conclusions with Theorem 9.3.
\end{enumerate}
\paragraph{Replayed equation-level computations.}
The two CM generation computations give \(h(K_{\lab{27a1}})\mid3\) and \(h(K_{\lab{288a1}})\mid128\), confirming the input of Proposition A.12(a,c). For the former, all 78,245 ideal memberships passed. For the latter, the list of 1,855,542 ideals below \(30,000,000\) and both half-list digests agree with the deposit. A second interval calculation bounds the generating-prime test by \(0.52159<R<0.55931\). Reductions and direct identities for the whole census, with five principal powers of exponents \(2,2,2,4,4\), prove the claimed divisibility. A fresh prime above 3 was used. The missing historical BNF basis prevents identifying its original mark; the proof verifies its own marks throughout. These computations concern fields different from those of Theorem~\ref{thm:main}.

Both CM \(S\)-unit local images have dimension 13. The global support of the twelve regenerated \lab{288a1} units, the divisor of its thirteenth generator and the two compatible local markings were checked. The exhaustive representative searches matched the deposited labelled survivors, including empty cases: 138,316 across forty \lab{27a1} cases (276,556 including twenty additional depth-three comparisons) and 30,756 across forty \lab{288a1} cases. The latter include 30,720 deep region-B configurations. The auxiliary sieves eliminated four and six classes at 89 and 43, respectively. Geometry checks covered 1,440 and 960 labelled fibre points. These finite comparisons do not by themselves exclude points at arbitrary depth; that deduction uses the cited disc and formal-group arguments.

\paragraph{Scope of verification.}
Theorem~B(a) is cited, not reproved here: Jaswal supplies the global descent and the step from finite representatives to all depths. In addition to the replay comparisons above, we independently checked the six oriented marked logarithm differences used in the \lab{288a1} depth test and all sixteen marked \lab{27a1} differences modulo \(11^3\), accounting for nonunit divisions. This verifies the precision needed in those finite tests, not every claimed digit or the global argument. The three field certificates in the separate public package do not depend on these computations.

\paragraph{Clarification of the two empty-support rows (Jaswal, Tables S12(f) and S14).}
For region B at level one with \(\bar w=5\) in the \lab{27a1} branch, the two configurations with empty support \(S'\) are the base configurations at \(P_0\) and \(\tau P_0\). Their fixed-part vector is zero and hence belongs to \(\Sigma\). They must not be included in a blanket fixed-vector nonmembership statement. They are instead excluded in the noncentral branch by the separate tangent condition of Proposition~9.6(f) and Lemma~9.8: \(h'=(\delta_v(B)-\delta_v(\eta_v))_v\) is not in \(\Sigma\). In the published second-program coordinates, the two images under the saved annihilator are \((8,0,3,2,8,10,2,7,10,1,2)\) and \((3,4,6,10,0,3,5,10,10,2,2)\), both nonzero. The exact central fibre remains a base case of the cited argument. For the 62 nonempty configurations the fixed and mixed tests apply. This clarifies the wording, not the result or the contents of Jaswal's original supplement.

\section{Data, verification, and disclosures}
The accompanying certificate package \cite{BTL} contains a manifest, marked ideals with their algebraic witnesses, verifiers, expected outputs and directed score inputs for all three fields. See its \texttt{README.md} for clean-workspace instructions and the extent of the available replays. The \(c\) cutoff and full comparisons use different ceilings and must not be interchanged. The normalized public payload is bound to the archived arithmetic; targeted tests and archived full computations are distinct forms of verification. No new full arithmetic replay of the final packaging is claimed. The package does not reproduce the inherited equation-level descent.

\paragraph{Contribution, review status, and AI assistance.}
This work forms part of an independent research project exploring what humans and AI can discover together.

Christine Hughes directed the research and coordinated its verification. OpenAI models through ChatGPT and Codex developed the mathematical arguments, wrote and executed the computational verifiers, reviewed the results and drafted the manuscript.

The contributor understands the research at a conceptual level but has not independently verified the mathematical proofs. Computational certificates are provided for independent examination, and corrections are welcomed.

This preprint has not undergone external peer review.
\clearpage

\appendix
\section{Defining polynomials}\label{app:poly}
Write \(P_E(U)=\sum_{k=0}^{24}a_k U^k\). Table~\ref{tab:coeff} specifies each polynomial exactly. The machine-readable table also supplies the coefficients of \(G_E(X)=P_E(X+1)\) used in the author's release.
\begin{center}
\refstepcounter{table}\label{tab:coeff}\textbf{Table \thetable.} Coefficients in the marked variable \(U\).\\[4pt]
{\small\begin{tabular}{rrrr}\toprule
\(k\)& \texttt{864a1} & \texttt{864b1} & \texttt{864c1}\\\midrule
24 & 1 & 1 & 1 \\
23 & 888 & 14496 & -864 \\
22 & 133032 & -805920 & 253920 \\
21 & 10548536 & 40282016 & 6720416 \\
20 & -137630160 & -711642816 & -63727296 \\
19 & 555674112 & 8127383040 & -419166720 \\
18 & 206125080 & -72313832640 & 9542909760 \\
17 & -7712349696 & 515636960256 & -75092419584 \\
16 & 3454336512 & -2912154375168 & 378832530432 \\
15 & 205017345536 & 12951668830208 & -1436085932032 \\
14 & -1255658652672 & -45468549685248 & 4436653596672 \\
13 & 4048784941056 & 126526505091072 & -11719951515648 \\
12 & -7826991376976 & -279499763115008 & 27150279058432 \\
11 & 6338611954944 & 488032555843584 & -55678421385216 \\
10 & 13862440597248 & -664053862514688 & 101142670098432 \\
9 & -66033344606976 & 680264103444480 & -162117495767040 \\
8 & 146924850074112 & -478422730506240 & 227436972441600 \\
7 & -226797486465024 & 151250488786944 & -275470329839616 \\
6 & 263690497999872 & 118906803781632 & 282331079442432 \\
5 & -236118643605504 & -217623482597376 & -238499854811136 \\
4 & 162202281836544 & 174478545911808 & 160621739900928 \\
3 & -83371623432192 & -90034727288832 & -82513763500032 \\
2 & 30395621081088 & 31330186297344 & 30275297869824 \\
1 & -7043100180480 & -6934744793088 & -7057050697728 \\
0 & 782375630400 & 758487711744 & 785478057984 \\
\bottomrule\end{tabular}}
\end{center}
\section{Step function supplied to the explicit formula}\label{app:weights}
The first 75 entries in increasing index order are displayed below. Reflect them about the midpoint to obtain the remaining 75 entries, so \(g_{149-i}=g_i\) for \(0\le i<75\).
\begin{center}\small\begin{tabular}{rrrrrrrrrr}
352 & 486 & 607 & 730 & 855 & 981 & 1111 & 1241 & 1374 & 1509 \\
1648 & 1791 & 1935 & 2082 & 2232 & 2384 & 2538 & 2696 & 2855 & 3017 \\
3181 & 3347 & 3516 & 3686 & 3858 & 4031 & 4207 & 4383 & 4562 & 4741 \\
4921 & 5102 & 5284 & 5467 & 5649 & 5828 & 6006 & 6181 & 6355 & 6526 \\
6696 & 6862 & 7026 & 7188 & 7346 & 7502 & 7654 & 7802 & 7947 & 8089 \\
8226 & 8359 & 8488 & 8613 & 8733 & 8849 & 8960 & 9065 & 9166 & 9262 \\
9352 & 9437 & 9516 & 9589 & 9657 & 9719 & 9775 & 9824 & 9868 & 9906 \\
9937 & 9962 & 9981 & 9994 & 10000 \\
\end{tabular}\end{center}

Direct integer summation gives \(\sum g_i=875210,\ R_0=6617875262,\ R_1=6616327400\). These numbers determine the pole and moment allowances. The full vector determines every prime weight.

\end{document}